\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Convex geometry of empty and underfilled windows in an ideal Fermi gas},pdfauthor={Mark Gladden},pdfsubject={C181 / A62U2-001, private broader v0.7, final Ultra Pass B2}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\conv}{conv}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\PP}{\mathcal P}
\newcommand{\II}{\mathcal I}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\chord}{\mu}
\title{Convex geometry of empty and underfilled windows\\in an ideal Fermi gas}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
The probability of emptying a large region of a zero-temperature ideal Fermi gas depends on the geometry of both the observation window and the occupied momentum region. For independently variable full-dimensional compact convex bodies in fixed dimension, we obtain a positive hard-hole action at speed $R^{d+1}$. Its $(d+1)$st root satisfies a separate Brunn--Minkowski inequality, with equality precisely for positive homothets. Central symmetrization therefore increases the action strictly unless the varied body is already centrally symmetric, while preserving every directional width. A confinement profile determines every subtypical exact-count and lower-tail action; its power integrals are the hard-hole actions of Cartesian powers. A separate planar limit, in which a finite-ended rectangle grows in both radius and aspect, expresses the pressure through the momentum chord law. Matching the mean and hole cost gives sharp triangular-law and constant-chord bounds for every interior depletion rate. Lower equality identifies a chord distribution; upper equality also identifies a sheared box. Analytic proofs establish the general-body results. Saved scoped Lean evidence supports the planar strict-interior statement under named one-dimensional and elliptic inputs, with zero and mean endpoints documented separately.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Private revised manuscript v0.7. Analytic and formal scope are specified in Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
An empty window in a degenerate Fermi gas is a collective rare event. Its cost is not determined by the expected number of particles alone. Even before interactions or temperature are introduced, the geometry of the occupied momentum region changes which modes can remain exponentially well confined to a spatial aperture. The same modes govern the cost of leaving a prescribed number of particles behind.

For a spherical window and a spherical sea, Gouraud, Le Doussal and Schehr derived the large-hole exponent and coefficient from radial determinant formulas~\cite{gouraud}. The one-dimensional sine process has a much more detailed theory: the varying-barrier asymptotics of Bothner, Deift, Its and Krasovsky~\cite{bdikI,bdikII,bdikReview} and the density large deviations of Holcomb and Valk\'o~\cite{holcomb} describe both strong depletion and excess counts. Our first question is geometric: what remains true when the spatial and momentum bodies can be varied independently, without a radial or product decomposition?

The answer is a shape functional whose $(d+1)$st root is separately concave, with a rigid equality case. Its proof uses a fixed-cell Laurent-polynomial problem, a relative comparison of exponentially small spectral defects, and compactness of rescaled concave roofs. The fixed-cell ingredients have close precedents in pluripotential theory and semigroup limits~\cite{bbl,witt}; transferring them to the continuum hard determinant is an additional step. Classical Brunn--Minkowski theory supplies the volume inequality and equality criterion~\cite{gardner}, but strictness must survive the shrinking relative-hole limit.

The second question is what a hard-hole measurement misses. We show that a whole decreasing confinement profile, rather than its integral alone, controls subtypical counts. Tensor powers of the one-particle operator recover its power integrals. These are mathematical probes in successively higher fixed dimensions; they do not represent independent species in the original gas. An elementary Bernoulli argument then gives the probability of an exact integer count, including situations where no differentiability of the limiting pressure has been assumed.

Finally, a finite-ended planar rectangle provides an explicit and separately controlled regime. As both radius and aspect tend to infinity, the pressure becomes an integral over momentum half-chords. Their first two moments fix the mean and hole action. Within convex seas, those two measurements bound the entire depletion curve sharply between fitted triangular and constant-chord laws. This last statement is an asymptotic comparison at a common absolute quota. It is distinct from the matched-width symmetrization law and from an ordering of finite-window probabilities.

The main conclusions are Theorem~\ref{thm:hole} for the hard-hole action and Theorem~\ref{thm:depletion} for every exact subtypical integer quota. Theorems~\ref{thm:rectangle} and~\ref{thm:extrema} give the separate explicit rectangle experiment. Spectral threshold estimates for general pairs of domains, including those of Marceca--Romero--Speckbacher~\cite{marceca} and Kulikov--Dam Larsen~\cite{kulikov}, are important predecessors. The claims addressed here are the limiting singular determinant, its strict geometric equality case, and the resulting local count action.

\section{Model and the two limits}\label{sec:model}
Let $A,F\subset\R^d$ be compact convex bodies with nonempty interior, with $d\ge1$ fixed. The stationary spinless ideal Fermi projection has kernel
\begin{equation}\label{eq:kernel}
 K_F(x,y)=\frac1{(2\pi)^d}\int_F e^{ip\cdot(x-y)}\,dp.
\end{equation}
An arbitrary $F$ is a prescribed sharp occupied momentum region. It need not be the ground-state sea of isotropic quadratic dispersion. No interacting or positive-temperature ensemble is included in this model.

Let $N_R$ count points in $RA$, and write $K_R=\one_{RA}K_F\one_{RA}$ for the compressed operator. Its nonzero eigenvalues $\lambda_j(R)$ lie in $(0,1)$, with finite sum. The mean coefficient and generating function are
\begin{equation}\label{eq:dpp}
\begin{aligned}
 \nu&=\frac{|A||F|}{(2\pi)^d},& \E N_R&=\nu R^d,\\
 \E z^{N_R}&=\det(I+(z-1)K_R).
\end{aligned}
\end{equation}
These determinantal identities are standard; Soshnikov's Theorem~2, Eq.~(1.28), gives the count generating function, and Hough--Krishnapur--Peres--Vir\'ag's Theorem~7 gives the independent Bernoulli eigenvalue representation~\cite{soshnikov,hkpv}. In particular, $N_R$ is distributed as a sum of Bernoulli variables with success parameters $\lambda_j(R)$.

Define the hard cost and the negative-field cost by
\begin{equation}\label{eq:costs}
\begin{aligned}
 H(R;A,F)&=-\log\Prob(N_R=0),\\
 H_u(R;A,F)&=-\log\E e^{-uRN_R},\qquad u\ge0.
\end{aligned}
\end{equation}
The field itself grows as $uR$. A fixed missed-detection probability is a different observation regime: if a particle is detected with fixed efficiency $\eta<1$, Jensen's inequality gives a no-click cost at most $-\nu R^d\log(1-\eta)$, rather than the hard speed $R^{d+1}$.

Sections~\ref{sec:hole}--\ref{sec:boxes} hold the bodies fixed as $R\to\infty$. Section~\ref{sec:rectangle} instead takes the actual closed rectangle
\begin{equation}\label{eq:rectangle}
 W_{R,T}=[-RT,RT]\times[-R,R]
\end{equation}
with $R,T\to\infty$ along an arbitrary joint path. Its count scale is $TR^2$ and its action scale is $TR^3$. A fixed-body theorem at each fixed aspect does not itself justify this moving-aspect limit.

\section{The convex-body hard-hole law}\label{sec:hole}
\begin{theorem}[Fixed bodies and strict shape comparison]\label{thm:hole}
Fix an integer $d\ge1$ and compact convex bodies $A,F\subset\R^d$ with nonempty interiors. For the projection kernel \eqref{eq:kernel} and the count in $RA$, with $A,F$ held fixed as $R\to\infty$, the limit
\begin{equation}\label{eq:J}
 J(A,F)=\lim_{R\to\infty}\frac{H(R;A,F)}{R^{d+1}}
\end{equation}
exists and belongs to $(0,\infty)$. It is symmetric under exchange of $A,F$, invariant under their independent translations, and separately homogeneous of degree $d+1$. It is monotone under inclusion in either body and obeys
\begin{equation}\label{eq:affine}
 J(MA,M^{-\mathsf T}F)=J(A,F)
\end{equation}
for every invertible linear $M$. For fixed $A$ and full-dimensional convex $F,G$,
\begin{equation}\label{eq:BM}
\begin{aligned}
 J(A,F+G)^{1/(d+1)}\ge{}&J(A,F)^{1/(d+1)}\\
 &+J(A,G)^{1/(d+1)}.
\end{aligned}
\end{equation}
Equality holds exactly when $F$ and $G$ are positive homothets, allowing translation. The corresponding statement holds in the spatial body with $F$ fixed.
\end{theorem}
Here $F+G=\{p+q:p\in F,q\in G\}$ is Minkowski addition. The theorem asserts separate concavity of the root; it does not assert a joint concavity in two freely varying bodies.

\subsection{Why the singular determinant requires relative control}
The proof, given in Appendix~\ref{app:transfer}, starts from the torus of period $2\pi n$ with the frequency lattice $n^{-1}\Z^d\cap F$, sets $R=sn$ for fixed small $s$, and writes its hole determinant as the Gram determinant of Laurent monomials on the angular complement of $sA$. A monic extremal-norm construction produces a concave roof $g_{s,F}$ with
\begin{equation}\label{eq:cell}
 D_s(A,F)=\lim_{n\to\infty}\frac{H^T(sn;A,F)}{n^{d+1}}
 =2\int_F g_{s,F}(p)\,dp.
\end{equation}
Witt Nystr\"om's Theorems~3.6 and 3.8 supply the relevant subadditive directional limit~\cite{witt}. Bayraktar--Bloom--Levenberg's Theorem~5.1 and Remark~5.2 are the closest fixed-cell Gram-asymptotic precedent~\cite{bbl}; their polynomial-body assumptions are not silently substituted for the Laurent construction here.

An absolute approximation to $K_R$ is insufficient because a defect $1-\lambda_j$ can be exponentially small in $R$. Positive bandlimited windows spread torus functions into the plane and fold plane functions onto the torus. Applied to whole low-leakage subspaces, these maps compare defects multiplicatively. The scale-free uncertainty bounds of Egidi--Veseli\'c and Kovrijkine imply
\begin{equation}\label{eq:leakage}
 1-\lambda_j\ge e^{-C_0R}
\end{equation}
uniformly in the small cell ratio needed here~\cite{egidi,kovrijkine}. This makes the additive spreading error small relative to every relevant defect. Min--max and summation give, for small fixed $s$, some $b>0$, and any fixed $\alpha>0$,
\begin{equation}\label{eq:relative}
\begin{aligned}
 H(R;A,F)&\ge H^T(R;A,(1-bs)F)\\
 &\qquad-O(R^d),\\
 H(R;A,F)&\le H^T(R;A,(1+\alpha)F)\\
 &\qquad+O(R^d).
\end{aligned}
\end{equation}
The $O(R^d)$ error is one order below the hard action. Taking $n\to\infty$, removing $\alpha$, and then sending $s\downarrow0$ yields the continuum limit. This is not an exchange of two limits justified only by fixed-$R$ quadrature convergence. Positivity follows from the independent trial-space packing in Appendix~\ref{app:profile}: it supplies order $R^d$ modes with defects at most $e^{-cR}$ for some $c>0$.

\subsection{Why equality is rigid}
Products of same-grade monic polynomials put the Minkowski sum of the roofs for $F$ and $G$ inside the roof for $F+G$. To retain equality information, stretch all roof heights by $s^{-(d+1)}$ before taking a common Hausdorff-convergent subsequence. Their limiting volumes are the positive numbers $J/2$, and their projections remain the original bodies. Classical Brunn--Minkowski equality forces the two limiting roofs to be homothetic; projection forces $F,G$ to be homothetic. The converse follows from homogeneity. Strictness at every fixed $s$, without this compactness argument, would not establish strictness of the limiting action.

\begin{corollary}[Matched directional widths]\label{cor:sym}
Let $F^{\sym}=(F-F)/2$. Then
\begin{equation}\label{eq:sym}
 J(A,F^{\sym})\ge J(A,F),
\end{equation}
with equality exactly when $F$ is centrally symmetric up to translation. The same statement holds for $A^{\sym}$.
\end{corollary}
Indeed $F$ and $-F$ have identical concentration spectra by complex conjugation. Their widths agree, and the support-function identity gives $w_{F^{\sym}}(e)=w_F(e)$ for every unit vector $e$. The area or volume generally changes, so this is not an equal-mean comparison.

\begin{corollary}[A ball at fixed mean width]\label{cor:ball}
Let $B$ be the unit Euclidean ball and let $\bar w(A)$ be the spherical average of the directional widths of $A$. Then
\begin{equation}\label{eq:ball}
 J(A,B)\le\frac{2}{(d+1)^2\Gamma(d+1)}
 \left(\frac{\bar w(A)}2\right)^{d+1}.
\end{equation}
Equality holds only for a ball, up to translation.
\end{corollary}
Minkowski averaging over rotations yields the ball of radius $\bar w(A)/2$. If $A$ is not a ball, one nontranslate rotation already gives a strict improvement. Inclusion and dilation sandwiches give continuity for the averaging limit. The coefficient is the spherical result of Gouraud--Le Doussal--Schehr, Eq.~(3)~\cite{gouraud}. Neither corollary asserts a fixed-volume extremum or a finite-$R$ inequality.

\section{Exact counts and a confinement profile}\label{sec:depletion}
Restrict attention to the finite set of modes $\lambda_j\ge1/2$, of cardinality $M_R$. In decreasing eigenvalue order, set
\begin{equation}\label{eq:profile}
 a_j=-\frac1R\log(1-\lambda_j),\qquad
 h_R(t)=R^{-d}\#\{j\le M_R:a_j>t\}.
\end{equation}
The cutoff prevents an infinite count at $t=0$. The uncertainty bound puts the support of $h_R$ in a fixed interval $[0,C]$.

\begin{theorem}[Profile, Cartesian powers and local depletion]\label{thm:depletion}
There is a bounded, nonincreasing, compactly supported profile $h=h_{A,F}$, unique up to null sets, such that $h_R\to h$ in every finite $L^p(dt)$ and at positive continuity points of its right-continuous version. It has $h(0+)=\nu$ and, for every fixed integer $n\ge1$,
\begin{equation}\label{eq:tensor}
 J(A^{\times n},F^{\times n})=\int_0^\infty h(t)^n\,dt.
\end{equation}
For every nonnegative integer sequence $k_R$ with $k_R/R^d\to x\in[0,\nu)$,
\begin{equation}\label{eq:local}
\begin{aligned}
 \frac{-\log\Prob(N_R=k_R)}{R^{d+1}}&\longrightarrow\II_{A,F}(x),\\
 \frac{-\log\Prob(N_R\le k_R)}{R^{d+1}}&\longrightarrow\II_{A,F}(x),\\
 \II_{A,F}(x)&=\int_0^\infty(h(t)-x)_+\,dt.
\end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{eq:dual}
\begin{aligned}
 \PP_{A,F}(u)&:=\lim_{R\to\infty}\frac{H_u(R;A,F)}{R^{d+1}}
                  =\int_0^u h(t)\,dt,\\
 \II_{A,F}(x)&=\sup_{u\ge0}\{\PP_{A,F}(u)-ux\}.
\end{aligned}
\end{equation}
The rate is continuous, convex, decreasing and positive below $\nu$, with $\II(0)=J(A,F)$ and $\II(\nu)=0$.
\end{theorem}

\subsection{Hard holes determine the profile}
The one-particle operator for a Cartesian power has eigenvalues $\prod_{i=1}^n\lambda_{j_i}$. Its near-one defect satisfies
\begin{equation}\label{eq:tensordefect}
 \max_i(1-\lambda_{j_i})\le1-\prod_i\lambda_{j_i}
 \le n\max_i(1-\lambda_{j_i}).
\end{equation}
Thus the leading confinement cost of a tuple is the minimum of its constituent exponents. Low-mode tuples contribute only $O(R^{nd})$ to a hard cost of order $R^{nd+1}$. Layer cake gives \eqref{eq:tensor}. Every power dimension $nd$ is fixed before $R\to\infty$; no estimate uniform in $n$ is claimed.

Helly compactness gives subsequential decreasing limits of $h_R$. Their power integrals are all fixed by \eqref{eq:tensor}. Moment determinacy on the bounded range of $h_R$, followed by uniqueness of a decreasing rearrangement, identifies every such limit. This recovers the entire profile from hard-hole data on Cartesian powers, not from the original single number $J(A,F)$.

The initial value requires more than a fixed-threshold eigenvalue count. Translation continuity gives $\Tr(K_R-K_R^2)=o(R^d)$ and hence $M_R/R^d\to\nu$. To exclude a macroscopic family with merely subexponential defects, pack finitely many interior spatial cubes with nearly full phase volume and localize eroded-band trigonometric spaces in them. The same positive sinc-power windows give at least $bR^d$ modes with defects $\le e^{-c_bR}$ for every $b<\nu$. Therefore $h(0+)\ge b$ for all such $b$, proving $h(0+)=\nu$. Appendix~\ref{app:profile} records the construction.

\subsection{An exact lattice event, without a smooth saddle}
For $0\le k\le M_R$, let $S_R(k)=R\sum_{j=k+1}^{M_R}a_j$. One success pattern realizes exactly $k$ particles by occupying the $k$ most expensive modes to leave empty. Conversely, at most $2^{M_R}$ high-mode patterns can realize a lower-tail event. The Bernoulli representation gives the finite inequalities
\begin{equation}\label{eq:finitecount}
\begin{aligned}
 S_R(k)-M_R\log2
 &\le-\log\Prob(N_R\le k)\\
 &\le-\log\Prob(N_R=k)\\
 &\le S_R(k)+k\log2+2\nu R^d.
\end{aligned}
\end{equation}
Because $M_R/R^d\to\nu$, a quota with $k_R/R^d\to x<\nu$ satisfies $k_R\le M_R$ eventually. After division by $R^{d+1}$, the entropy and low-mode terms disappear. Since
\begin{equation}\label{eq:layercount}
 \frac{S_R(k)}{R^{d+1}}=\int_0^C(h_R(t)-k/R^d)_+\,dt,
\end{equation}
this proves both limits in \eqref{eq:local}. It does not rely on differentiating a limiting pressure or replacing an exact lattice probability by an interval probability.

The lower-tail rate at $x=\nu$ is zero by monotonicity and continuity from below. Exact masses for sequences approaching the mean from above require an additional argument. Appendix~\ref{app:excess} records the separately controlled upper spectral edge and the fixed-body mean endpoint. Formula \eqref{eq:local}, by itself, supplies no excess-count law.

\subsection{A finite moment reconstruction bound}
For $0<x<\nu$, let $g_x(z)=(1-x/z)_+$ for $z>0$, with $g_x(0)=0$. On $[0,\nu]$ it is $1/x$-Lipschitz. If $b_n$ is its degree-$n$ Bernstein approximant and
$zb_n(z)=\sum_{j=1}^{n+1}c_jz^j$, then
\begin{equation}\label{eq:bernstein}
 \left|\II(x)-\sum_{j=1}^{n+1}c_jJ(A^{\times j},F^{\times j})\right|
 \le\frac{\nu J(A,F)}{2x\sqrt n}.
\end{equation}
This follows from the binomial variance bound on the approximation error and integration against $h(t)\,dt$. Input errors $\epsilon_j$ add $\sum_j|c_j|\epsilon_j$ to the right side. The guarantee concerns limiting hard actions; neither their acquisition nor stable conversion of high-degree polynomials to monomials is automatic.

\section{Shape comparisons for partial depletion}\label{sec:softshape}
\begin{theorem}[Shape and counting field]\label{thm:softshape}
For fixed compact convex $A\subset\R^d$ with nonempty interior, negative-tilt strengths $u,v>0$, and compact convex bodies $F,G\subset\R^d$ with nonempty interiors,
\begin{equation}\label{eq:softBM}
\begin{aligned}
 \PP_{A,F+G}(u+v)^{1/(d+1)}\ge{}&\PP_{A,F}(u)^{1/(d+1)}\\
 &+\PP_{A,G}(v)^{1/(d+1)}.
\end{aligned}
\end{equation}
It is strict whenever $F,G$ are not positive homothets. The scaling rule is
\begin{equation}\label{eq:softscale}
 \PP_{A,bF}(bu)=b^{d+1}\PP_{A,F}(u),\qquad b>0.
\end{equation}
The same assertions hold on exchanging $A,F$.
\end{theorem}
The proof uses the weighted norm
\begin{equation}\label{eq:weightednorm}
 W_{n,u}(p)=\max\{\norm{p}_{E_s,\infty},
                         e^{-uns/2}\norm{p}_{\mathbb T^d,\infty}\}.
\end{equation}
Products add their fields, and the relative transfer controls $z+(1-z)(1-\lambda)$ uniformly for $z=e^{-uR}\in[0,1]$. The same rescaled-roof argument proves strictness. Fields must add in \eqref{eq:softBM}; ordinary degree-$(d+1)$ homogeneity in $F$ at a fixed finite $u$ would already contradict $\PP(u)\sim\nu u$ near zero. Proportional scaling of body and field gives equality, but no converse restriction on fields is asserted once both pressures saturate.

\begin{corollary}[Strict depletion comparison at a common quota]\label{cor:depletion}
If $F$ is not centrally symmetric up to translation, then
\begin{equation}\label{eq:strictdepletion}
 \II_{A,F^{\sym}}(x)>\II_{A,F}(x),\qquad 0\le x<\nu.
\end{equation}
For a spherical sea, a ball maximizes the partial-depletion action at fixed mean spatial width and common absolute quota below the original body's mean, strictly unless the original body is a ball.
\end{corollary}
Apply \eqref{eq:softBM} to $F,-F$ at equal fields, then \eqref{eq:softscale}. This gives strict pressure improvement at the same final $u>0$. For $0<x<\nu$, evaluate the symmetral's variational formula at a positive maximizing field for the original body. For $x=0$, use a finite field at which the original pressure has saturated. The rotational argument is analogous. No derivative ordering of the profiles or comparison at equal fractions of different means follows.

\section{Product bodies and a finite polygon exhibit}\label{sec:boxes}
Let $A=\prod_i[-a_i,a_i]$ and $F=\prod_i[-b_i,b_i]$, and put $r_i=a_ib_i$. Write $h_1=L'$ for the exponential confinement profile of the unit sine operator. Tensorization gives
\begin{equation}\label{eq:box}
\begin{aligned}
 h_{A,F}(t)&=\prod_{i=1}^d r_i h_1(t/r_i),\\
 J(A,F)&=\int_0^{2\min_i r_i}\prod_{i=1}^d r_i h_1(t/r_i)\,dt.
\end{aligned}
\end{equation}
The product is at the eigenvalue level. Multiplying independent one-dimensional hole probabilities would give a different, incorrect answer.

For $r=(b,b^{-1})$ in two dimensions, the mean coefficient remains $4/\pi^2$, while the integration range in \eqref{eq:box} shrinks as $b\to\infty$ and $J\to0$. Thus even the hard action is not fixed by phase volume. This is a family of fixed-body limits taken first; it is not a claim of uniform asymptotics for a simultaneously varying $b$.

A saved finite certificate makes the matched-width comparison concrete without interpreting finite values as asymptotic estimates. Take $R=4$, $A=[-1,1]^2$, the triangle $\Delta=\conv\{(0,0),(2,0),(0,2)\}$, and its central symmetral $S=(\Delta-\Delta)/2$. Their areas are $2$ and $3$, although their directional widths agree. Table~\ref{tab:polygon} reports conservative intervals for actual continuum probabilities normalized by $R^3$.

\begin{table}[tb]
\centering\small
\caption{Saved finite-radius enclosures at $R=4$. Each interval bounds $-R^{-3}\log\Prob(N=k)$. The source uses rational polygon moments and a degree-29 Fourier approximation with determinant and resolvent remainder bounds.}\label{tab:polygon}
\begin{tabular}{@{}lll@{}}
\toprule
Sea & $k$ & Enclosure\\
\midrule
$\Delta$ & $0$ & $[0.0855898348,\ 0.0856078885]$\\
$S$ & $0$ & $[0.1564845869,\ 0.1565895652]$\\
$\Delta$ & $1$ & $[0.0450675142,\ 0.0451113164]$\\
$S$ & $1$ & $[0.0953127975,\ 0.0955729048]$\\
\bottomrule
\end{tabular}
\end{table}
Subtracting displayed outward endpoints gives increases of at least $0.07087669$ for a hole and $0.05020148$ for exactly one particle. These are two certified finite examples. They do not establish a general finite-size ordering, an equal-density comparison, or an error bar for $J$. The supplied arithmetic Lean fragment checks consequences of encoded interval endpoints; it does not formally validate the continuum determinant enclosure. Appendix~\ref{app:certificate} specifies that boundary.

\section{A planar chord law for long rectangles}\label{sec:rectangle}
Let $F\subset\R^2$ be fixed, compact, convex and full dimensional. Write its vertical sections as intervals of half-length $r(x)$, and set
\begin{equation}\label{eq:moments}
 M_j=\int r(x)^j\,dx,\qquad
 a=\max r,\qquad d_F=\frac{2M_1}{\pi^2}=\frac{|F|}{\pi^2}.
\end{equation}
The mean count in \eqref{eq:rectangle} is exactly $d_FTR^2$. The measure $\chord=r_\#(\one_{\operatorname{proj}_x F}\,dx)$ is the unnormalized positive half-chord law on $(0,a]$: Lebesgue measure is restricted to the horizontal projection of $F$ before pushforward.

\subsection{The one-dimensional input and its normalization}
For the sine operator $K_c(s,t)=\sin(c(s-t))/(\pi(s-t))$ on $[-1,1]$, define
\begin{equation}\label{eq:sine}
 L(v)=\lim_{c\to\infty}\frac{-\log\det[I-(1-e^{-cv})K_c]}{c^2}.
\end{equation}
Bothner--Deift--Its--Krasovsky's Part~I, Theorem~1.4 and Eq.~(1.25), gives the elliptic regime; its Corollary~1.13 gives the hard-gap regime including the saturation boundary~\cite{bdikI}. Part~II supplies the associated remainder analysis, and their later synthesis reviews these limits~\cite{bdikII,bdikReview}. Their discount is $e^{-2v_{\rm BDIK}}$: for a physical chord set $c=Rr$, $v_{\rm BDIK}=Ru/2$, and $\kappa=v_{\rm BDIK}/c=u/(2r)$. Only a fixed value of this ratio is needed. The stronger growing transition ranges discussed in the synthesis are not an input here.

To make the normalization explicit, use complete elliptic integrals with \emph{parameter} $m$,
\begin{equation}\label{eq:elliptic}
 B(m)=E(m)-(1-m)K(m),\quad B(0)=0,\ B(1)=1.
\end{equation}
For $0<v<2$, let $m\in(0,1)$ solve $v=2B(1-m)$. Then
\begin{equation}\label{eq:Lsine}
\begin{aligned}
 L(v)&=\frac{1-m}{2}+\frac2\pi B(1-m)B(m),\\
 h_1(v)&=L'(v)=\frac2\pi B(m).
\end{aligned}
\end{equation}
Thus $L(0)=0$, $h_1(0+)=2/\pi$, $L(v)=1/2$ for $v\ge2$, and $h_1$ decreases strictly on $(0,2)$. The integrals in BDIK's notation use the elliptic modulus; \eqref{eq:elliptic} uses its square. These published scalar facts and the named action-integral identity remain explicit inputs to the formal statement below.

\begin{theorem}[Finite-ended rectangle, joint scales]\label{thm:rectangle}
Let $R,T>0$ tend to infinity along any joint sequence, with no restriction on their relative growth. For the fixed sea $F$ above and the actual count in the closed rectangle \eqref{eq:rectangle}, the pressure satisfies
\begin{equation}\label{eq:chordpressure}
 \frac{-\log\E e^{-uRN_{R,T}}}{TR^3}\longrightarrow
 \Phi_F(u)=\frac1\pi\int r(x)^2L(u/r(x))\,dx
\end{equation}
for each fixed $u\ge0$, with zero integrand at $r=0$. The hard-hole limit is $M_2/(2\pi)$. For every nonnegative integer quota sequence with $k/(TR^2)\to q\in(0,d_F)$,
\begin{equation}\label{eq:rectrate}
\begin{aligned}
 \frac{-\log\Prob(N_{R,T}=k)}{TR^3}&\longrightarrow I_F(q),\\
 \frac{-\log\Prob(N_{R,T}\le k)}{TR^3}&\longrightarrow I_F(q),\\
 I_F(q)&=\max_{0\le u\le2a}\{\Phi_F(u)-uq\}.
\end{aligned}
\end{equation}
The unique interior optimizer obeys $\Phi'_F(u)=q$.
\end{theorem}
The count statements at $q=0$ and $q=d_F$ are given separately in Proposition~\ref{prop:rectendpoints}. This separation also matches the supplied formal evidence.

\subsection{Finite ends cannot be replaced by independent rays}
Exact Fourier duality exchanges the original rectangle and sea for spatial set $R\operatorname{diag}(T,1)F$ and a square momentum band. Let
$G(c;v)=-\log\det[I-(1-e^{-v})K_c]$. For every finite $R,T$, disjoint inscribed rectangles and a compression inequality give
\begin{equation}\label{eq:sandwich}
 \sum_j H_{\mathrm{box},j}\le H_{R,T}(u)
 \le\frac{RT}{\pi}\int G(Rr(x);uR)\,dx.
\end{equation}
The lower bound uses inclusion and Fischer's block determinant inequality. The upper bound follows by scalar Jensen on the spectral measure of the compressed operator with the convex function $-\log(1-\theta t)$. Appendix~\ref{app:rectangle} provides the finite-ended proof.

To attain the lower bound, fix the chord partition and a normalized longitudinal halfwidth $U$. A tile has physical width $2RU$ and fits a common vertical interval in its patch. Apply the fixed-box limit as $R,T\to\infty$ jointly: $R$ controls each tile's cost, while $T$ supplies the tile count. Only afterward send $U\to\infty$, refine the partition, and restore the projection endpoints. No unproved uniform fixed-aspect remainder is inserted into a moving aspect.

Murciano, Ruggiero and Calabrese use exact transverse Fourier factorization for a periodic lattice strip, Eqs.~(30)--(35), with charged moments in Section~3.3~\cite{murciano}. That is the closest dimensional-reduction comparison. Here the physical window has finite ends, the momentum sea is arbitrary convex, and the negative field grows with $R$; \eqref{eq:sandwich} controls the absence of exact sector independence.

\subsection{The integer count under a matched tilt}
For fixed $u$, the derivative of the normalized negative-field cost is the tilted mean divided by $TR^2$. Concavity and difference quotients identify its limit with $\Phi'_F(u)$. At an interior quota, the finite field matching the mean to the integer $k$ converges to the unique optimizer. Under that tilt the count is still a sum of independent Bernoulli variables.

Darroch's mode theorem places a mode at an integer mean~\cite{darroch}. Its countable-sum extension follows by truncation and adding one Bernoulli variable with the omitted mean. Since the tilted variance is at most $k$, Chebyshev and modal maximality yield
\begin{equation}\label{eq:mode}
 \Prob_u(N=k)\ge\frac{3}{4(4\sqrt{k}+3)},\qquad k\ge1.
\end{equation}
The extra logarithmic cost is negligible relative to $TR^3$, even on paths where $T$ grows extremely quickly. Untilting proves the local limit; a Chernoff/atom sandwich gives the lower tail. Appendix~\ref{app:rectangle} keeps this lattice step separate from pressure convergence.
Equation~\eqref{eq:mode} is an analytic estimate. The supplied native proof reaches the same exact-atom limit through a signed convex-dual bracket with error at most $\log(4(k+1))$; it does not formally verify this particular Darroch--Chebyshev constant.

\section{Sharp bounds from mean and hole cost}\label{sec:extrema}
Fix $M_1,M_2>0$ realized by a convex planar sea, and put
\begin{equation}\label{eq:fitted}
 c=M_2/M_1,\qquad a_0=3c/2.
\end{equation}
Let $B_*$ be the constant-half-chord box with halfwidth $c$ and horizontal length $M_1/c$. Let $\Delta_*$ have half-chords increasing linearly from $0$ to $a_0$ over length $2M_1/a_0$. Its half-chord law is uniform on $(0,a_0)$ with density $2M_1/a_0^2$. Both fit the original mean and hole cost; their projection widths are allowed to differ.

\begin{theorem}[Two-moment pressure and depletion order]\label{thm:extrema}
For every convex sea with these moments,
\begin{equation}\label{eq:order}
\begin{aligned}
 \Phi_{\Delta_*}(u)&\le\Phi_F(u)\le\Phi_{B_*}(u),&&u\ge0,\\
 I_{\Delta_*}(q)&\le I_F(q)\le I_{B_*}(q),&&0\le q\le d_F.
\end{aligned}
\end{equation}
At any one $q\in(0,d_F)$, equality on the left holds exactly when $\chord_F=\chord_{\Delta_*}$. Equality on the right holds exactly when $\chord_F=\chord_{B_*}$; it also forces $F$ to be a vertical shear and translation of the fitted box. At $q=0$ and $q=d_F$, every body in the class shares the same rate, respectively $M_2/(2\pi)$ and $0$.
\end{theorem}
Lower equality does not uniquely identify a triangle. A diamond with the same uniform half-chord law attains the same lower bound. Upper equality is geometrically stronger because constant parallel chord length and convexity force affine upper and lower boundary graphs.
The pressure inequalities in \eqref{eq:order} are proved analytically in Appendix~\ref{app:extrema}. The selected formal capstone establishes the strict-interior rate comparison and its equality cases. The endpoint values use the separate results in Proposition~\ref{prop:rectendpoints}.

\subsection{Convexity supplies the lower comparison}
Under the probability measure $r^2d\chord(r)/M_2$, let $V=1/r$. Then
\begin{equation}\label{eq:reciprocal}
 \E V=M_1/M_2,\qquad
 \Phi_F(u)=\frac{M_2}{\pi}\E L(uV).
\end{equation}
Jensen's inequality for the concave $L$ gives the upper box bound. A lower bound cannot be obtained by simply reversing Jensen. Convexity of $F$ makes $r$ concave and its superlevel length $w(t)=|\{x:r(x)\ge t\}|$ concave on $(0,a)$. The unweighted half-chord distribution therefore has nonnegative nondecreasing density $-w'$ on that interval, with a possible atom at $a$.

This shape constraint gives $c\le a\le3c/2$. Comparing that density with the fitted uniform density and then weighting by $r^2$ gives a signed measure with zero mass, zero first reciprocal moment, and sign pattern $-,+,-$ in the reciprocal variable. Its put-hinge integrals are nonpositive. Thus $V_F$ is below $V_{\Delta_*}$ in convex order, proving the lower pressure bound. Strict concavity on the unsaturated interval supplies strictness unless the laws agree. Appendix~\ref{app:extrema} gives the sign and endpoint-atom argument.

Roof-function extrema and level-set arguments are classical. Langharst--Putterman's Corollary~1.4 identifies the roof equality case in Berwald's moment inequality; their Lemma~2.1 develops the relevant Mellin comparison~\cite{berwald}. Those statements compare normalized power averages. The conclusion here is the full matched-$M_1,M_2$ pressure order, transferred strictly to each interior exact-count rate.

\subsection{Equal mean and equal hole cost do not fix depletion}
Take $M_1=1/2$, $M_2=1/3$. A wedge with $r(x)=x$ on $[0,1]$, a box with $r=2/3$ on an interval of length $3/4$, and a trapezoid with half-chords from $4/13$ to $12/13$ over length $13/16$ all have area one. All have mean coefficient $1/\pi^2$ and hole coefficient $1/(6\pi)$. At the common absolute quota $q=0.05$, numerical evaluation of the limiting formulas gives
\begin{equation}\label{eq:matchednumbers}
 \begin{aligned}
 I_{\Delta_*}(q)&\simeq0.009087167,\\
 I_{\mathrm{trap}}(q)&\simeq0.010038689,\\
 I_{B_*}(q)&\simeq0.010728668.
 \end{aligned}
\end{equation}
The strict separation follows analytically from Theorem~\ref{thm:extrema}; these decimal values are numerical diagnostics, not interval certificates. Figure~\ref{fig:matched} shows the full limiting curves. The same comparison need not hold at a finite rectangle: the saved $R=3,T=6,k=4$ diagnostic puts the box cost below the wedge cost. No finite-size stochastic order is claimed.

\begin{figure*}[tb]
\centering\includegraphics[width=\textwidth]{matched_shapes_and_rates.pdf}
\caption{Matching two measurements leaves different depletion laws. Left: the fitted wedge, an intermediate trapezoid and the fitted box with $M_1=1/2$, $M_2=1/3$; each is drawn in its own centered momentum coordinates with a common scale. A diamond can share the wedge's half-chord distribution. Right: numerical evaluation of the analytic limiting rates against $q/d_F$. The endpoints agree; every interior rate is strictly ordered. Curves are limiting formulas, not finite-window measurements or certified numerical enclosures. The figure script and tabulated values are included.}\label{fig:matched}
\end{figure*}

\section{Formal scope, endpoints and limitations}\label{sec:formal}
The general fixed-body results, Theorems~\ref{thm:hole}--\ref{thm:softshape}, are analytic. The supplied reviewed DRE9 capstone is the exact native declaration
\begin{quote}\small\raggedright
\path|C181Rectangle.ChordShape.closed_physical_rectangle_sharp_shape_rates|.
\end{quote}
It proves the actual closed-rectangle exact-count and lower-tail limits at strict interior $q$, the fitted-shape rate inequalities, both equality distributions, and the upper geometric conclusion. Its hypotheses retain compact convex full-dimensional momentum geometry, the actual Fourier point-process law, positive $R,T$ tending jointly to infinity along a countably generated filter, nonnegative integer quotas with $k/(TR^2)\to q$, $0<q<|F|/\pi^2$, \texttt{EllipticLossData}, and \texttt{OriginalEllipticActionIntegral}. Ordinary joint sequences are included. The first scalar package assumes the one-dimensional determinant limit, elliptic derivative and Legendre identities, a continuous inverse branch, its closed pressure formula, and saturation. The second assumes the stated integral identity for the prolate density. These are substantive analytic inputs; a standard-only axiom audit does not establish a concrete instance of them. The proof map lists every field and the exact source definitions.

The native Fourier convention is $e^{2\pi i\xi\cdot x}$, with angular sea $F$ represented by $F/(2\pi)$. The native chord law is the pushforward by $-r$; reflecting its coordinate gives the positive-halfwidth convention used here. Both translations are necessary for reading the formal statement literally.

\begin{proposition}[Separately established rectangle endpoints]\label{prop:rectendpoints}
In the same joint-scale geometry, every nonnegative integer quota sequence $k=o(TR^2)$ has exact-count and lower-tail rate $M_2/(2\pi)$. Every nonnegative integer quota sequence with $k/(TR^2)\to d_F$, including approach from above, has both rates zero.
\end{proposition}
The analytic endpoint arguments are in Appendix~\ref{app:rectangle}. The separate supplied native declarations are
\begin{quote}\small\raggedright
\path|C181Rectangle.original_closed_rectangle_zero_density_count_rates|,\\[3pt]
\path|C181Mean.original_closed_rectangle_mean_count_rates|.
\end{quote}
Their source deltas and saved detached checks are separate from the independently reviewed strict-interior Challenge/Solution pair. The mean proof in the supplied formal source constructs an inexpensive above-mean atom using a frequency-bin trial space, then interpolates; it does not assume a positive-field two-scale excess law.

The reviewed package records Lean~4.36.0 and a fixed Mathlib commit, with matching Challenge, Solution and native signatures. The three previously missing private parent archives are now supplied and match the hashes in that review's manifest. Source-only comparison also matches its 374-module native closure and the generated Model, Challenge and Solution files. This resolves the DRE9 source-delivery limitation. It does not constitute a fresh compilation, kernel replay or external venue receipt. The authenticated shape source explicitly transports the integrated chord-slope rate to the chord pressure used here. No proof build or public submission was performed for this revision.

The three displayed native declarations form a coherent possible group for later venue packaging. Each should retain an independently checkable statement with common reusable model imports. The endpoints must not inherit the strict-interior pair's review status merely by being placed in the same package, and no formal bridge to the arbitrary fixed-body theorem is supplied.
Pressure-order helper lemmas occur in the authenticated shape source, but pressure ordering is not a conjunct of the selected reviewed capstone. The private proof map distinguishes those helpers, the capstone, and the separate endpoint checks. Additional missing dependencies concern only deferred DRE10 material and are listed there.

The results do not give a uniform finite-radius remainder, quantitative stability of shape from nearly equal rates, experimental sample complexity, or a positive-temperature extension. The recent spherical thermal crossover of Del Vecchio Del Vecchio, Le Doussal and Schehr concerns a different joint limit~\cite{thermal}. Likewise, an inverse bound for finitely many uncertain limiting pressures would require a separate finite-window bias and acquisition analysis before being used with raw measurements. Other retained branches are catalogued in the short deferred-findings note accompanying this private draft.

\section*{Research process and AI contribution}
Mark Gladden conceived and directed the AbPh research workflow at EQP AI, engineered its prototype orchestration and catalyst-driven exploration, developed controls, and supervised criticism, repair, formalization and manuscript preparation. Generative AI contributed substantively to the problem formulation, mathematical derivations, proof drafts, numerical code, literature comparison, internal criticism, selected Lean formalization and writing. Internal AI reviews and saved formal checks are distinguished from independent human peer review. The results are theoretical and numerical; no experimental observations are reported. This revision reconstructs retained results from the supplied lineage through DRE13, expands proof steps from their existing sources, and incorporates the authenticated DRE9 parents. It does not incorporate a newly proposed mathematical strengthening.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited where their theorems and methods enter, and the contributors to Lean and Mathlib. Citation implies neither participation nor endorsement. The private editable project includes source and proof maps, precise primary-paper locators, figure code, the unchanged cumulative scientific archive, the supplied scoped formal packages, and exact references to the frozen v0.5. The narrower v0.5 pair-mark manuscript is not superseded or modified by this broader paper.

\appendix
\section{The fixed-cell construction and relative transfer}\label{app:transfer}
This appendix reconstructs the hard and negative-field arguments with the parameters needed for the continuum limit. Throughout, $A,F$ are fixed full-dimensional convex bodies. Translate them so that $0$ is interior to both. The constants may depend on these bodies and on fixed dimension.

\subsection{Complement Gram determinants}\label{app:gram}
Let $L=2\pi n$, $R=sn$, and use the physical torus $Q=[-L/2,L/2]^d$ with modes $k/n\in F$. In angular variables let $E_s=\mathbb T^d\setminus\operatorname{int}(sA)$. The hard determinant is the Gram determinant of $e^{ik\cdot\theta}$, $k\in nF\cap\Z^d$, for normalized Haar measure on $E_s$. For a finite field, replace Haar measure by density one on $E_s$ and $e^{-uns}$ on its complement. This is a complement Gram determinant, not the determinant of the removed region.

Choose an additive lexicographic order. For each permitted leading index $k$, minimize the norm \eqref{eq:weightednorm} over monic Laurent polynomials supported on $nF$ with lower indices in that order, and denote the logarithm of the infimum by $t(n,k)$. Drop the discounted full-torus term at the hard endpoint. Multiplication gives
\begin{equation}\label{eq:subadd}
 t(n+\ell,k+j)\le t(n,k)+t(\ell,j).
\end{equation}
The degree-index semigroup generates $\Z^{d+1}$: sufficiently large sections contain neighboring lattice points and occur at every sufficiently large degree. A fixed integral shift $k\mapsto k+nb$ embeds its cone in the nonnegative orthant. Its slice at degree one is compact.

The monomial competitor gives $t\le0$. A monic polynomial has full-torus $L^2$ norm at least one; an observability inequality on the fixed complement gives $t(n,k)\ge-C_sn$. Witt Nystr\"om's Theorems~3.6 and 3.8~\cite{witt} therefore give a convex directional limit along every interior sequence. Using degree rather than sum of coordinates only changes the homogeneous normalization on this cone. Its negative at degree one is the nonnegative concave roof $g_{s,F,u}$.

The extremal sup and $L^2$ norms differ by a polynomial factor. At any point of $E_s$, a support hyperplane to the convex hole selects a signed coordinate orthant pointing away from it. For $s$ sufficiently small, a box of fixed side based at the point lies in that orthant without meeting another periodic copy of the hole. Away from the hole the assertion is immediate. Along each coordinate, the integrated endpoint form of Videnskii's inequality gives oscillation at most $C_sn\sqrt\ell$ times the local sup on a segment of length $\ell$; see Totik, Eq.~(1.3)~\cite{totik}. A subbox of side $c_sn^{-2}$ therefore carries at least half the maximal modulus. The conclusion extends to complex polynomials by phase rotation.

For the finite field, the full-torus sup is at most the square root of the frequency count times the full-torus $L^2$ norm. After its discount, that norm is bounded by the weighted norm. Thus, uniformly in $u\in(0,\infty]$,
\begin{equation}\label{eq:normcompare}
 \norm{p}_{2,\mathrm{weighted}}\le W_{n,u}(p)
 \le C_sn^d\norm{p}_{2,\mathrm{weighted}}.
\end{equation}
The soft sup on the entire torus avoids an unwarranted interior-corner Bernstein--Markov assertion.

Gram--Schmidt makes the log determinant twice the sum of the logarithms of monic minimum $L^2$ norms. Equation~\eqref{eq:normcompare} changes that sum by $O(n^d\log n)$. The uniform linear bound on $t$, convergence along all interior sequences, and vanishing relative volume of convex boundary layers yield the Riemann sum
\begin{equation}\label{eq:weightedcell}
 D_s(F,u)=2\int_F g_{s,F,u}(p)\,dp.
\end{equation}
For $b>0$, comparison of real grades $bn$ with adjacent integers gives
\begin{equation}\label{eq:cellscale}
 D_s(bF,u)=b^{d+1}D_s(F,u/b).
\end{equation}
Both the band and the exponent are monotone in grade. At $u=\infty$, this reduces to hard homogeneity. The related weighted Gram theorem of Bayraktar--Bloom--Levenberg assumes its positive-orthant body condition, including their Eq.~(2.1)~\cite{bbl}; the direct Laurent construction above verifies the needed premises for the present body pair.

\subsection{Positive windows on entire subspaces}\label{app:windows}
Enclose $A$ in $[-a,a]^d$ and choose $s$ so that $RA\subset[-L/8,L/8]^d$. Let $M=[-L/4,L/4]^d$ and
\begin{equation}\label{eq:window}
 w=\one_M*\eta,\qquad
 \eta(x)=\prod_{i=1}^d c_{\beta,m}\,\operatorname{sinc}(\beta x_i)^{2m},
\end{equation}
where $\operatorname{sinc}(t)=\sin(t)/t$, $\beta=32/L$, $m=\lfloor\delta L/64\rfloor$, and the constants normalize each factor to integral one. Its Fourier support is in $[-\delta,\delta]^d$. In the variable $t=\beta x_i$, the normalizing integral is at least $c/\sqrt m$, whereas the tail beyond $|t|=4$ is at most $2\cdot4^{1-2m}/(2m-1)$. Hence
\begin{equation}\label{eq:windowbounds}
\begin{gathered}
 0\le w\le1,\quad w|_{RA}\ge1-e,\quad e\le C_de^{-c\delta L},\\
 \sum_{\ell\in L\Z^d}w(x+\ell)\le1.
\end{gathered}
\end{equation}
The last inequality follows from disjoint translates of $M$ before convolution. The positive sinc-power construction also appears in Azimifard, v1, Lemma~8.1~\cite{azimifard}; the source/version index records the subsequent withdrawal of that preprint for incorporation into joint work. The support, normalization and tail estimates required here are supplied directly above.

Let $S$ be any whole spectral subspace whose leakage Rayleigh quotient is at most $q\le1/4$. In the torus-to-plane direction, $f\mapsto wf_{\rm per}$ has the padded Fourier support. Its squared norm inside $RA$ is at least $(1-e)^2(1-q)\norm f^2$. Off the hole, the sum of translated squared weights is at most one. Above points in the hole, noncentral weights sum to at most $e$, so their squares sum to at most $e^2$. The outside-plane mass is therefore at most $(q+e^2)\norm f^2$.

In the other direction, use the fold
\begin{equation}\label{eq:fold}
 f\longmapsto\sum_{\ell\in L\Z^d}w(\,\cdot+\ell)f(\,\cdot+\ell).
\end{equation}
The product $wf$ is integrable by Cauchy--Schwarz, has a continuous compactly supported Fourier transform, and its periodization has only the sampled padded frequencies. Weighted Cauchy--Schwarz gives convergence and bounds the outside mass by $q\norm f^2$. Inside the hole, the central term has norm at least $(1-e)\sqrt{1-q}\norm f$, while the aliases have norm at most $\sqrt e\norm f$. For small $e$, the fold is injective on all of $S$, with destination leakage at most $Cq$. This excludes cancellation on subspaces, rather than only testing individual eigenvectors.

\subsection{The order of the padding choices}\label{app:padding}
The complement of the hole is thick on cubes of side $8(a+1)R$ with a fixed positive thickness fraction, for sufficiently small $s$. In the torus estimate this side fits the period. All spectra fit a fixed frequency box. Egidi--Veseli\'c's Theorem~2.1, Eq.~(14), and the Euclidean Kovrijkine bound give \eqref{eq:leakage}, with $C_0$ independent of $n$ and small $s$~\cite{egidi,kovrijkine}.

First choose a sufficiently large $K$, then set the spreading bandwidth $\delta=Ks$. Because $\delta L=2\pi KR$, the squared window error is smaller than the uniform minimum leakage. Next choose $b$ using the inradius of $F$ so that the shrunken band $(1-bs)F$ plus the padding lies in $F$, and only then reduce $s$ so $1-bs>0$. The source bands remain inside $F$; this prevents a circular dependence of $C_0$ on the padding constant. For folding, fix any expansion $(1+\alpha)F$, choose a positive padding inside its spare bandwidth, and then take $n$ large at fixed $s$.

Min--max on the first $j$ source modes yields relative comparisons of ordered defects. For $z\in[0,1]$, if $q'\le Cq$ and $C\ge1$, then
\begin{equation}\label{eq:discountcompare}
 z+(1-z)q'\le C[z+(1-z)q].
\end{equation}
Each high-concentration index costs at most $\log C$. There are $O(R^d)$ such indices by the trace bound. The remaining total logarithmic cost is also $O(\Tr K_R)=O(R^d)$. This proves \eqref{eq:relative} uniformly for hard and negative fields.

Let $B_s=D_s(F,u)/s^{d+1}$. Using \eqref{eq:cellscale} and monotonicity in the field gives
\begin{equation}\label{eq:limitsqueeze}
 (1-bs)^{d+1}B_s\le\liminf_{R\to\infty}\frac{H_u(R)}{R^{d+1}}
 \le\limsup_{R\to\infty}\frac{H_u(R)}{R^{d+1}}\le B_s.
\end{equation}
The fixed expansion is removed before this display. Monotonicity in hole size and the discount exponent fills all radii between consecutive $sn$. The uncertainty and trace estimates make the continuum limsup finite; the left inequality bounds $B_s$ as $s\downarrow0$. The gap between the two outer bounds consequently tends to zero. The independent trial-space packing in Appendix~\ref{app:profile} supplies order $R^d$ modes with defects at most $e^{-cR}$, for some $c>0$. This proves positivity of the hard action and of the action at each fixed $u>0$.

\subsection{Strictness after decompactification}\label{app:rigidity}
For clarity, a closed hypograph here is the closure of $\{(p,z):p\in\operatorname{int}F,\ 0\le z\le g_{s,F,u}(p)\}$; its projection is all of $F$. For the same degree $n$, multiplication obeys
$W_{n,u+v}(pq)\le W_{n,u}(p)W_{n,v}(q)$. Therefore the closed hypograph above $F+G$ contains the Minkowski sum of the hypographs above $F,G$. The hard statement follows by omitting the discounted terms. The method is related to volume-root inequalities for Okounkov bodies, for example Yuan's Theorem~B~\cite{yuan}; the present observable and continuum transfer are different.

Stretch all three heights by $s^{-(d+1)}$. Their volumes tend to the respective positive pressures divided by two. A nonnegative concave roof of volume $V$ over a base $F$ has maximum height at most $(d+1)V/|F|$, because the cone from its maximum to the full base lies below it. Thus the rescaled roofs lie in bounded cylinders. A common Hausdorff subsequence preserves projection, volume and Minkowski inclusion. The limiting roofs are full dimensional. If the continuum root inequality is an equality, classical Brunn--Minkowski equality makes these two summands positive homothets, and their projections make $F,G$ homothetic~\cite{gardner}. At the hard endpoint homothety is also sufficient. The exact Fourier singular-value duality supplies the spatial statements. No uniqueness of a limiting roof is needed.

\section{Profile convergence and the small-field endpoint}\label{app:profile}
For the high-mode profile in \eqref{eq:profile}, $M_R\le2\nu R^d$ and $0\le a_j\le C$. For a fixed Cartesian power $n$, tuples with a low factor have product at most $1/2$, so their total hard cost is at most $2(\Tr K_R)^n$. On high tuples, \eqref{eq:tensordefect} gives an error at most $\log n$ per tuple. Consequently the normalized discrepancy between the hard cost in dimension $nd$ and $\int h_R^n$ is at most
\begin{equation}\label{eq:tensorerror}
 \frac{2\nu^n+(2\nu)^n\log n}{R}.
\end{equation}
Theorem~\ref{thm:hole}, applied in each fixed dimension $nd$, identifies all limiting power integrals. On the bounded interval $[0,C]$, push forward Lebesgue measure by any Helly limit of $h_R$. Its zeroth moment is $C$, and its positive moments are \eqref{eq:tensor}. Polynomial density on $[0,2\nu]$ identifies that measure. Two nonincreasing functions with the same value distribution agree almost everywhere; this identifies every Helly limit. Dominated convergence then gives convergence in $L^p$, $1\le p<\infty$.

To locate its initial height, use the exact variance identity and translation continuity:
\begin{equation}\label{eq:variance}
\begin{aligned}
 R^{-d}\Tr(K_R-K_R^2)
 &=\int_{\R^d}|K_F(0,y)|^2\\
 &\quad\cdot\bigl[|A|-|A\cap(A+y/R)|\bigr]\,dy\\
 &\longrightarrow0.
\end{aligned}
\end{equation}
The integrand is dominated by $|A||K_F(0,y)|^2$, which is integrable by Plancherel. Since $|\one_{[1/2,1]}(\lambda)-\lambda|\le2\lambda(1-\lambda)$, this proves $M_R/R^d\to\nu$, but not yet $h(0+)=\nu$.

Fix $0<b<\nu$. Choose finitely many disjoint interior cubes $Q_i^0$ whose total volume is close to $|A|$, with slightly larger concentric cubes $Q_i^0\subset M_i^0\subset D_i^0\Subset A$ and disjoint $D_i^0$. Erode $F$ to $F'$ with $F'+[-\delta,\delta]^d\subset F$ and
\begin{equation}\label{eq:packingvolume}
 \frac{|F'|\sum_i|Q_i^0|}{(2\pi)^d}>b.
\end{equation}
After multiplying lengths by $R$, let $V_i$ be the entire space of periodic $F'$-band trigonometric polynomials on $Q_i$, with its physical $L^2(Q_i)$ norm. Choose $w_i=\one_{M_i}*\eta_R$ with fixed padding bandwidth and sinc power proportional to $R$. Its collar error is $\epsilon_R=O(e^{-cR})$, and $w_i\ge1-\epsilon_R$ on $Q_i$. For an arbitrary $f_i\in V_i$, put $g_i=w_i f_{i,\mathrm{per}}$. The Fourier support of $g_i$ lies in $F$.

The translates of $M_i$ by the period lattice of $Q_i$ have bounded overlap $C_i$, independent of $R$. For $x\in Q_i$, convolution and the collar tail give
\[
 \sum_{\ell:x+\ell\notin D_i}w_i(x+\ell)
 \le C_i\epsilon_R,\qquad
 \sum_\ell w_i(x+\ell)\le C_i.
\]
Indeed, the first sum has no contribution from convolution displacements shorter than the collar; for longer displacements use the overlap bound. Since $0\le w_i\le1$, these also bound the corresponding sums of squares. Consequently, uniformly for every linear combination $f_i\in V_i$,
\[
 \|\one_{D_i}g_i\|_2\ge(1-\epsilon_R)\|f_i\|_2,
 \quad \|g_i\|_2^2\le C_i\|f_i\|_2^2,
\]
\[
 \|\one_{D_i^c}g_i\|_2^2
       \le C_i\epsilon_R\|f_i\|_2^2.
\]
Only the functions $\one_{D_i}g_i$ with distinct cube labels have disjoint support; no orthogonality of windowed modes within one cube is asserted. For $f=(f_i)_i\in\bigoplus_iV_i$, this disjointness and the fixed number of cubes imply
\[
 \left\|\sum_i g_i\right\|_2
 \ge(1-\epsilon_R-C\sqrt{\epsilon_R})
              \left(\sum_i\|f_i\|_2^2\right)^{1/2},
\]
while the squared mass of the sum outside $RA$ is at most
$C\epsilon_R\sum_i\|f_i\|_2^2$.
Thus the map $f\mapsto\sum_i g_i$ is injective for large $R$ and has exponentially small leakage on its whole image. Its dimension is
$(|F'|\sum_i|Q_i^0|/(2\pi)^d+o(1))R^d$. Min--max gives at least $bR^d$ modes with defects at most $e^{-c_bR}$ for large $R$. Taking $R\to\infty$ first and then $b\uparrow\nu$ proves $h(0+)=\nu$. No positive lower bound on $c_b$ as $b\uparrow\nu$ is required.

For the negative field, the logarithm of $q+e^{-uR}(1-q)$ differs from $-R\min(u,-R^{-1}\log q)$ by a bounded amount on each high mode. Low modes contribute at most $2\nu R^d$. This proves \eqref{eq:dual}; cutting the decreasing profile at height $x$ proves its variational form even at jumps. The finite Bernoulli inequalities \eqref{eq:finitecount} then prove the local and lower-tail rates. Compact support gives continuity in $x$, and $h(0+)=\nu$ gives strict positivity for every $x<\nu$.

\section{Mean and excess counts for fixed bodies}\label{app:excess}
This is a separate spectral-edge argument retained from DRE2. It is not obtained by changing the sign of $u$ in a bound for defects from one.

\begin{proposition}[The positive-field edge]\label{prop:excess}
For fixed convex $A,F$ as in Theorem~\ref{thm:hole}, the finite, convex limit
\begin{equation}\label{eq:positivepressure}
 Q(u)=\lim_{R\to\infty}R^{-(d+1)}\log\E e^{uRN_R},\qquad u\ge0,
\end{equation}
has $Q'(0+)=\nu$. For every integer sequence $k_R/R^d\to x>\nu$, exact mass and upper tail have the common rate
\begin{equation}\label{eq:excessrate}
 I_+(x)=\sup_{u\ge0}\{ux-Q(u)\}\in(0,\infty).
\end{equation}
When $k_R/R^d\to\nu$, the exact-mass rate at speed $R^{d+1}$ is zero.
\end{proposition}

\subsection{Independent tail and relative inside-mass bounds}\label{app:positiveedge}
A total-degree Taylor approximation, as in Azimifard, v1, Proposition~12.1~\cite{azimifard}, gives the following elementary estimate for the Fourier restriction kernel on bounded $A\times F$. The approximation has degree $M-1$ and rank at most $\binom{M+d-1}{d}$. Its Hilbert--Schmidt remainder is bounded by
\begin{equation}\label{eq:taylortail}
 \sqrt{\nu R^d}\left(\frac{eDR}{M}\right)^M
\end{equation}
for a body-dependent $D$. The discrete restriction kernel with columns $L^{-d/2}e^{ik\cdot x/n}$ has the same Taylor bound, with prefactor squared $|RA|L^{-d}\#(nF\cap\Z^d)=O(R^d)$. The bound is uniform for small $s$ and bounded padded seas. Squaring the Hilbert--Schmidt remainder and using its rank bound gives, in either model, for every $B'>0$ some $J_{B'}=O_{B'}(R^d)$ with
\begin{equation}\label{eq:tracetail}
 \sum_{j>J_{B'}}\lambda_j\le e^{-B'R}.
\end{equation}
This summed tail controls infinitely many tiny occupancies even after amplification by $e^{UR}$ on a fixed field interval $0\le u\le U$.

On a continuum subspace with concentration at least $\lambda$, the fold \eqref{eq:fold} retains an inside norm at least
\begin{equation}\label{eq:insidefold}
 [(1-e)\sqrt\lambda-\sqrt e]\norm f.
\end{equation}
Fix $U<\infty$ and $B>U$. In the window \eqref{eq:window}, take bandwidth $\delta=K_Bs$ with $K_B$ large enough that $e\le e^{-(B+1)R}$ for large $R=sn$. The inball of $F$ gives $b_B$ fixed so that spreading from $(1-b_Bs)F$ fits inside $F$, and folding from $F$ fits inside $(1+b_Bs)F$; then restrict to small $s$. Both maps contract the full $L^2$ norm by \eqref{eq:windowbounds} and weighted Cauchy--Schwarz. Spreading retains at least $(1-e)\sqrt\lambda$ of the source norm inside the hole. Folding gives \eqref{eq:insidefold}. On whole subspaces with $\lambda\ge e^{-BR}$ both lower bounds are positive and induce $\lambda_j^{\rm dest}\ge(1-o(1))\lambda_j^{\rm source}$ by min--max. The logarithms $\log(1+(e^{uR}-1)\lambda_j)$ then lose only $o(1)$ per retained mode.

Choose $B'>B+U$ in \eqref{eq:tracetail}. The modes below $e^{-BR}$ among the first $J_{B'}$ cost at most $J_{B'}e^{-(B-U)R}$, and the remaining summed logarithms cost at most $e^{UR-B'R}$. These bounds are uniform on $0\le u\le U$ and apply to both comparison models. Controlling only an operator-norm error would not justify this step.

The positive-field torus norm rewards the inside of the window, so its sup/$L^2$ estimate needs a different geometric fact from Appendix~\ref{app:transfer}. The inscribed ball provides a cone of uniform aperture and length at every hole point: use directions toward its concentric half-ball from outside that half-ball, and a small ball about the point from inside. For each cone axis, rational approximation gives linearly independent integer vectors strictly inside a narrower cone; compactness of the possible axes gives a finite set of such frames. Nonnegative combinations of the selected vectors remain in the cone, and a common sufficiently small box in the frame coordinates fits within its length. Pullback by a frame matrix keeps frequencies integral and of order $n$; the matrix need not be unimodular. Applying the one-sided endpoint estimate along each box axis gives the polynomial sup/$L^2$ factor even at a rotated corner. Outside the hole, use the exterior boxes of Appendix~\ref{app:gram}. With the weighted norm having density $e^{uns}$ on the hole and one outside it, the same monic-product and Riemann-sum construction gives a cell action $D_s^+(F,u)$; the norm comparison uses the inward cones on the hole and the exterior boxes on its complement. Let $b_\pm=1\pm b_Bs$. At fixed $s$, take $n\to\infty$ on the two comparison bands first. Their normalized cell actions are $D_s^+(b_\pm F,u)/s^{d+1}$. The grade argument gives $D_s^+(bF,u)=b^{d+1}D_s^+(F,u/b)$, also for the positive weight. Monotonicity in $u$ therefore puts the continuum liminf and limsup between $b_-^{d+1}D_s^+(F,u)/s^{d+1}$ and $b_+^{d+1}D_s^+(F,u)/s^{d+1}$. Spatial inclusion and monotonicity in the field fill the intermediate radii. The tail bound gives a uniform bound on the normalized actions for bounded $u$, so sending $s\downarrow0$ closes the gap. There is no vanishing-padding limit at fixed $s$. Convexity gives local uniform convergence in the interior of the field interval; at zero, convexity with the zero value and the uniform bound also bounds the action by a constant times $u$. This proves \eqref{eq:positivepressure} locally uniformly on $u\ge0$.

Fix $\epsilon>0$. Cover $A$ by finitely many grid cubes with disjoint interiors and total volume at most $|A|+\eta$. After dilation by $R$, for a cube of side $hR$, use a concentric periodic cell of side $(1+\gamma)hR$ and an intermediate cube of side $(1+\gamma/2)hR$. Smooth the intermediate indicator by the positive sinc-power kernel of Appendix~\ref{app:transfer}, with fixed Fourier padding $[-\delta,\delta]^d$. The collar width is a fixed multiple of $R$, so the resulting window satisfies $w\ge1-e_R$ on the original cube and the noncentral translated weights sum to at most $e_R$, where $e_R\le C e^{-cR}$ and $c>0$ may depend on $\eta,\gamma,\delta$.

For every function with Fourier support in $F$, replace its restriction to that cube by
\[
 \frac{1}{w(x)}\sum_{\ell}w(x+\ell)f(x+\ell),
\]
where the sum runs over the enlarged cell's period lattice. Weighted Cauchy--Schwarz bounds the restriction error in operator norm by $\sqrt{e_R}/(1-e_R)$. The folded numerator contains only the cell frequencies in $F+[-\delta,\delta]^d$; division by the fixed nonvanishing $w$ does not increase its rank. Taking the direct sum over the fixed finite cover, then restricting to $RA$, gives a finite-rank approximation to Fourier restriction. Its rank $J$ obeys
\[
 \limsup_{R\to\infty}\frac{J}{R^d}
 \le\frac{(|A|+\eta)(1+\gamma)^d
                |F+[-\delta,\delta]^d|}{(2\pi)^d}.
\]
Choose $\eta,\gamma,\delta>0$ first so that the right side is strictly below $\nu+\epsilon$. The squared operator error is exponentially small. Min--max therefore yields, for some $t_\epsilon>0$ and all sufficiently large $R$,
\[
 J\le(\nu+\epsilon)R^d,\qquad
 \lambda_{J+1}\le e^{-2t_\epsilon R}.
\]
The operator estimate alone does not pay for the infinite tail. Combine it with \eqref{eq:tracetail}, taking a trace cutoff with exponent greater than $1$, and restrict to $0<u<\min(t_\epsilon,1)$. The first $J$ logarithms are at most $uR$ each; the finitely many terms up to that trace cutoff are exponentially negligible, and the remaining sum is bounded by $e^{uR}\sum_{j>J_B}\lambda_j$. Hence $Q(u)\le(\nu+\epsilon)u$. Jensen's inequality gives $Q(u)\ge\nu u$. Sending $u\downarrow0$ and then $\epsilon\downarrow0$ proves $Q'(0+)=\nu$. No uniform positive lower bound on $t_\epsilon$ as $\epsilon\downarrow0$ is required. Contemporary deep concentration estimates, such as Kulikov--Dam Larsen's Theorem~1.6, are related spectral results but do not identify the present full rate or shape law~\cite{kulikov}.

\subsection{Conversion to an exact upper count}\label{app:uppercount}
Put $d_j=-\log\lambda_j$ in nondecreasing order and $C_R(k)=\sum_{j\le k}d_j$. On bounded field intervals,
\begin{equation}\label{eq:positivehinge}
 \log\E e^{uRN_R}=\sum_j(uR-d_j)_++O_U(R^d).
\end{equation}
For an upper bound $X$ on $k/R^d$, inscribe axis-aligned product boxes in $A$ and $F$, with positive products of halfwidths $r_i$. Choose constants $C_i>2r_i/\pi$ with $\prod_iC_i>X$, and retain the first $\lceil C_iR\rceil$ one-dimensional modes on each axis. Bonami--Karoui's Theorem~1 and Eqs.~(9)--(10) apply with bandwidth $c=Rr_i$ and index proportional to $R$: their conditions are $n\ge3$ and $c\le\pi n/2$~\cite{bonami}. The elliptic integral in Eq.~(9) is bounded at this fixed positive index-to-bandwidth ratio, and the comparison factors in Eq.~(10) have logarithm $O(\log R)$. Hence each retained axis cutoff has occupancy at least $e^{-C'_iR}$. Tensorization and inclusion supply more than $k$ modes of the original pair with occupancy at least $e^{-C_XR}$. Thus $u_R=d_k/R\le C_X$ for all large $R$.

Writing $A_R(u)=\sum_j(uR-d_j)_+$, the ordered-cost identity is
\[
 u_RRk-A_R(u_R)=C_R(k)
       =\sup_{u\ge0}\{uRk-A_R(u)\};
\]
ties at $d_k$ do not change it. Equation~\eqref{eq:positivehinge} and the Chernoff bound therefore give
\[
 C_R(k)-O_X(R^d)\le-\log\Prob(N_R\ge k)
                    \le-\log\Prob(N_R=k).
\]
The pattern occupying the first $k$ modes gives the upper estimate
\[
\begin{split}
 -\log\Prob(N_R=k)\le{}&C_R(k)+2\nu R^d\\
                     &+C_0R(M_R-k)_+.
\end{split}
\]
Indeed every unoccupied mode below $1/2$ costs at most $2\lambda_j$, while each additional unoccupied high mode costs at most $C_0R$ by \eqref{eq:leakage}. If $k\ge M_R$, the last term vanishes. If $k/R^d\to\nu$, it is $o(R^{d+1})$ because $M_R/R^d\to\nu$.

The maximizing fields $u_R$ stay in a fixed compact interval. Local uniform convergence to $Q$, together with the preceding exact dual identity, gives
\[
 \frac{C_R(k)}{R^{d+1}}
       \longrightarrow\sup_{u\ge0}\{ux-Q(u)\}.
\]
For $x>\nu$, this is positive because $Q'(0+)=\nu$ and finite by the product-box bound. At $x=\nu$ it is zero: Jensen gives $Q(u)\ge\nu u$, and $u=0$ attains zero. The finite inequalities therefore establish the excess and exact-mean statements separately from the depletion argument.

The one-dimensional density LDP on both sides is already present in Holcomb--Valk\'o's Theorem~1 and Eqs.~(6)--(7)~\cite{holcomb}; no one-dimensional density-deviation priority is claimed here. Proposition~\ref{prop:excess} concerns fixed bodies and a scalar count. It supplies neither a joint-scale rectangle excess theorem for $q>d_F$ nor an upper-tail version of the strict symmetrization comparison.

\section{Finite-ended rectangle pressure and local counts}\label{app:rectangle}
\subsection{The finite sandwich}\label{app:sandwich}
Fourier restriction and its adjoint have the same nonzero spectrum. A linear change of dual variables shows that the rectangle $W_{R,T}$ with sea $F$ has the same determinant as spatial set $R\operatorname{diag}(T,1)F$ with square sea $[-1,1]^2$. On this representation use the longitudinal band projector $P$ and the $x$-diagonal family
\begin{equation}\label{eq:slicemult}
 M(x)=P_y\one_{R J_{x/(RT)}}P_y,
\end{equation}
where $J_x$ is the vertical section of $F$ and $P_y$ is the transverse unit-band projector. The physical nonzero spectrum is that of $PMP$ on the range of $P$.

For $f_\theta(t)=-\log(1-\theta t)$, scalar Jensen on each compression eigenvector gives
$\Tr f_\theta(PMP)\le\Tr P f_\theta(M)P$. The diagonal of $P$ is $1/\pi$; changing variables yields the right side of \eqref{eq:sandwich}. This is the classical Berezin--Lieb compression argument, as developed for instance in the Appendix, Theorem~A.1 and Eqs.~(A.1)--(A.2), of Laptev--Safarov~\cite{laptev}. For each fixed $R$, comparison with the enclosing interval gives a finite trace; taking $\theta\uparrow1$ gives the hard bound. On the fixed finite projection interval of $F$, with maximum half-chord $a$, inclusion and field monotonicity give
\[
0\le R^{-2}G(Rr(x);uR)\le R^{-2}G(Ra;\infty)=O(1)
\]
for large $R$, with contribution zero at $r(x)=0$. The same majorant applies at the hard field. The fixed-chord scalar limit and dominated convergence therefore yield the limiting upper integrals in the rescaled $x$ coordinate.

For finitely many disjoint spatial boxes inside the stretched sea, restriction can only reduce the cost. Fischer's inequality for the positive block matrix $I-\theta K$ makes its determinant at most the product of its diagonal-block determinants. Hence the negative log on the union is at least the sum of the box costs. Increasing finite-dimensional compressions and trace-norm convergence justify the same inequality for the trace-class operators. The off-diagonal blocks are not assumed to vanish.

For fixed normalized halfwidths $U,r$, the tile has physical sides $2RU,2Rr$. On a one-dimensional factor with bandwidth parameter $c$, the empirical survival tail of the depths $-c^{-1}\log(1-\lambda_j)$ uses modes $\lambda_j\ge1/2$ and mass $1/c$ per mode. Its support is uniformly bounded by \eqref{eq:leakage} and its height by the trace bound. Replacing the negative-field logarithm by its depth hinge costs $O(c)$ in total (bounded error per retained mode and the summed contribution of the low modes). Thus \eqref{eq:sine} gives convergence of the integrated tails; monotone difference quotients identify the tail limit $h_1=L'$ at its continuity points. This uses the scalar input directly. For tensor-product modes, the defect is between the larger factor defect and twice that defect. The normalized depth is therefore the minimum of the two factor depths up to $(\log 2)/R$; products with a low factor have total cost $O(R^2)$. The tail of the minimum factorizes in the two empirical coordinates. Dominated convergence then gives
\begin{equation}\label{eq:boxpressure}
 \lim_{R\to\infty}\frac{H_{\rm box}(R;u)}{R^3}
 =Ur\int_0^u h_1(v/U)h_1(v/r)\,dv.
\end{equation}
Dividing by $2U$ and then sending $U\to\infty$ yields $r^2L(u/r)/\pi$. For the hard limit, integrate over the complete support of the profiles.

Choose a finite partition of compact subintervals of the horizontal projection of $F$. On each cell of width $b_j$, choose an interval of vertical halfwidth $s_j$ contained in every section there. The two endpoint functions of a convex sea are continuous on compact subsets of the projection interior, so these common intervals approximate the section lengths as the mesh is refined. For fixed $U$ and partition, the patch has physical width $RTb_j$: it fits $\lfloor Tb_j/(2U)\rfloor$ tiles with physical sides $2RU,2Rs_j$. In the joint limit, $R\to\infty$ applies \eqref{eq:boxpressure} to each fixed normalized tile shape while $T\to\infty$ makes the tile count divided by $T$ tend to $b_j/(2U)$. Send $U\to\infty$ afterward, refine the partition, and then restore the endpoint neighborhoods. The resulting lower bound matches the upper integral. Dominated convergence uses the enclosing maximum chord and the one-dimensional hard bound. This proves the pressure and hard limits without the general fixed-body theorem.

\subsection{Interior atoms}\label{app:atoms}
Let $b=TR^2$, $v=TR^3$, and $f_{R,T}(u)=-v^{-1}\log\E e^{-uRN}$. For $0<u<2a$,
\begin{equation}\label{eq:rectderivative}
 \Phi_F'(u)=\frac1\pi\int r(x)h_1(u/r(x))\,dx.
\end{equation}
It is continuous and strictly decreasing from $d_F$ to zero: for each unsaturated $u$, a positive-measure set of longer chords lies in the strict interval of $h_1$. Dominated convergence justifies the derivative. Concavity squeezes $f'_{R,T}(u)\to\Phi'_F(u)$ by difference quotients at fixed positive $u$.

For interior $q$, the unique finite nonnegative field $u_{R,T}$ matching the tilted mean to $k$ exists for large $R,T$. Bracketing between two fixed fields about the limiting optimizer gives $u_{R,T}\to u(q)$. Since $|f'_{R,T}|\le d_F$ on $u\ge0$, pressure convergence also holds at the moving field. The Bernoulli parameters under this normalized tilt are
\begin{equation}\label{eq:tiltedBernoulli}
 p_j(u)=\frac{e^{-uR}\lambda_j}{1-\lambda_j+e^{-uR}\lambda_j}.
\end{equation}
Their sum is $k$ and their variance is at most $k$.

For a countable Bernoulli sum, truncate once the omitted mean is less than one and add one Bernoulli variable with precisely that parameter. This keeps the integer mean, and the total-variation discrepancy vanishes with the tail mean. Darroch's finite theorem therefore makes $k$ a mode of the limit law. At least $3/4$ of its mass is within $2\sqrt{k}$ of $k$, giving \eqref{eq:mode}. The logarithmic penalty divided by $TR^3$ tends to zero because $k=O(TR^2)$ and $\log(TR^2)/(TR^3)\to0$. The untilting identity is
\begin{equation}\label{eq:untilt}
 -\log\Prob(N=k)=H_{u_{R,T}}-u_{R,T}Rk
                  -\log\Prob_{u_{R,T}}(N=k).
\end{equation}
This proves the atom limit. Chernoff bounds the lower-tail probability from above and the atom bounds it from below.

\subsection{Zero-density quotas}\label{app:zero}
Bernoulli-sum masses are log-concave without internal zeros: finite generating polynomials have real nonpositive roots, and truncation passes the property to the countable limit. The hard limit is known. Interpolate log masses between zero and $\lfloor q_0b\rfloor$ for any fixed $q_0\in(0,d_F)$. At $k=o(b)$ the latter interpolation weight vanishes, so the limiting upper cost is no more than the hard cost. The negative tilt at $u=2a$ gives the reverse bound. This covers vanishing positive quotas as well as literal holes. The same Chernoff/atom sandwich gives the lower tail.

\subsection{The mean, including approach from above}\label{app:mean}
One inexpensive witness strictly to the right of the mean is sufficient. Inscribe a fixed momentum box of positive halfwidths $\alpha,\beta$ in $F$. Operator monotonicity gives stochastic domination by its Bernoulli count. For that box the concentration eigenvalues are products $\lambda_i(RT\alpha)\lambda_j(R\beta)$. There are $n=\lfloor cRT\rfloor$ first-coordinate eigenvalues at least $1/2$ for some $c>0$. For example, Karnik--Romberg--Davenport's Corollary~3 supplies such a count~\cite{karnik}.

Choose $m=\lceil CR\rceil$ with $cC>d_F+2$. Each of the first $n$ rows can be represented by a transverse sine count followed by thinning with probability at least $1/2$. Holcomb--Valk\'o's Theorem~1 gives an open positive-density interval above $m$ with probability at least $e^{-C_1R^2}$~\cite{holcomb}; the normalization here is their interval length $4R\beta$, with process index two. Retaining its first $m$ points costs at most an additional factor $2^{-m}$. Independence of Bernoulli rows therefore gives
\begin{equation}\label{eq:meanwitness}
 \Prob_F(N\ge(d_F+1)b)\ge e^{-C_2v}
\end{equation}
for a fixed $C_2$.

Since $\log\E e^N\le(e-1)d_Fb$, counts above $(C_2+2)v$ have smaller exponential probability for large $R$. Some integer $j\ge(d_F+1)b$ below this cutoff consequently has mass at least $e^{-C_3v}$. Here $\log v/v\to0$ absorbs the number of candidate integers. Interpolate by log-concavity from the interior atom at $\lfloor(d_F-\epsilon)b\rfloor$ to this witness. For any $k/b\to d_F$, the witness weight is at most $(\epsilon+o(1))/(1+\epsilon+o(1))$. The limsup cost is at most
\begin{equation}\label{eq:meaninterpolation}
 I_F(d_F-\epsilon)+\frac{C_3\epsilon}{1+\epsilon}.
\end{equation}
Letting $\epsilon\downarrow0$ proves zero exact cost. The tail is at least the atom. This uses a one-dimensional excess estimate only to build a witness; it does not assume a two-dimensional positive-field limit. The separately supplied Lean mean proof uses a frequency-bin trial-space construction instead, with the same endpoint conclusion.

\section{Two-moment extremizers and equality}\label{app:extrema}
Write $\chord$ for the half-chord law under $dx$. The upper and lower endpoints of the vertical sections are respectively concave and convex on the projection interval. Their difference makes $r$ concave. Its superlevel intervals obey
\begin{equation}\label{eq:levels}
 (1-\theta)\{r\ge s\}+\theta\{r\ge t\}
 \subset\{r\ge(1-\theta)s+\theta t\}.
\end{equation}
Their lengths $w$ are therefore concave on $(0,a)$. Local absolute continuity gives $d\chord=f(r)\,dr$ there with $f=-w'\ge0$ nondecreasing. A plateau can produce an atom at $a$; there are no other interior atoms and no mass at zero. No smooth boundary assumption is required.

\subsection{The maximum chord and the matched uniform law}\label{app:peak}
For the continuous part, use the probability measure proportional to $r\,dr$ on $(0,a)$. Its covariance of $r$ with nondecreasing $f$ is nonnegative, as follows from the integral of $(r-s)(f(r)-f(s))$. Hence
\begin{equation}\label{eq:momentconstraint}
 \frac{\int_0^a r^2f(r)\,dr}{\int_0^a rf(r)\,dr}\ge\frac{2a}{3}.
\end{equation}
A positive endpoint atom strengthens this bound, and a pure atom has ratio $a$. Together with $r\le a$, this gives
\begin{equation}\label{eq:peakbounds}
 c\le a\le a_0=3c/2.
\end{equation}
Equality $a=a_0$ requires a constant continuous density and no top atom. The moments fix its density to $2M_1/a_0^2$, precisely the fitted triangular law.

\subsection{The sign of the reciprocal comparison}\label{app:convexorder}
Let $\sigma$ be the law of $V=1/r$ under $r^2d\chord/M_2$, minus the corresponding fitted triangular probability law. It has zero mass and zero first moment. Unless the laws agree, $a<a_0$. In the $r$ coordinate, the nondecreasing $f$ minus the fitted constant changes sign at most once from negative to positive. The possible top atom is positive, and the interval $(a,a_0)$ contains only the negative triangular density. Positive weighting by $r^2$ and reversal under $r\mapsto1/r$ yield the sign pattern $-,+,-$ in the reciprocal coordinate. In particular it is strictly negative on $(1/a_0,1/a)$.

Define the put-hinge difference
\begin{equation}\label{eq:hinge}
 D(t)=\int(t-v)_+\,d\sigma(v).
\end{equation}
At continuity points, $D'(t)=\sigma(({-\infty},t])$. This cumulative difference starts nonpositive, can cross to nonnegative at most once, and approaches zero from above in the final negative sign block. The equal first moment gives $D(t)\to0$ as $t\to\infty$. It follows that $D\le0$ everywhere, and $D<0$ on $(1/a_0,1/a)$. The standard hinge representation for convex tests therefore puts $V_F$ below $V_{\Delta_*}$ in convex order. Applying the concave test $L(uv)$ proves the lower pressure bound.

For $0<u<2a_0$, the interval
$(1/a_0,\min(1/a,2/u))$ is nonempty when the laws differ. The hinge difference is strictly negative there, while $L(uv)$ has strictly negative curvature there. The lower pressure comparison is therefore strict throughout that field range. No strict comparison after both pressures saturate is asserted.

For the upper bound, Jensen in \eqref{eq:reciprocal} gives
\begin{equation}\label{eq:boxJensen}
 \Phi_F(u)\le\frac{M_2}{\pi}L(uM_1/M_2)=\Phi_{B_*}(u).
\end{equation}
If the law is nonconstant and $0<u<2a$, some positive mass lies in the strictly concave range and the support is not a singleton. Thus the inequality is strict. If $r$ is constant almost everywhere, interior continuity makes it constant on the projection interior. The concave upper boundary and convex lower boundary differ by a constant, so both are affine. Taking the closure gives the stated vertical shear and translation of a box.

\subsection{Strict rate order}\label{app:strictorder}
At $0<q<d_F$, every body's optimizer lies strictly between zero and its saturation field. If the lower laws differ, evaluate the $F$ variational formula at the fitted triangle's optimizer. The strict lower pressure inequality gives $I_F(q)>I_{\Delta_*}(q)$. If the upper laws differ, evaluate the box variational formula at $F$'s optimizer and use strict Jensen. This gives $I_{B_*}(q)>I_F(q)$. Equality of laws gives equality of all pressures and rates. The common endpoint values follow from the moments and the mean slope. These proofs compare entire nonlinear tests; Berwald moment inequalities alone do not supply the exact-count conclusion.

\section{Finite certificate and numerical scope}\label{app:certificate}
The polygon certificate retained in Table~\ref{tab:polygon} expands the Fourier restriction kernel to total degree $29$, giving rank $465$ in two dimensions. Exact rational polygon moments form the finite Gram data. Dyadic matrix residuals bound the finite spectral gap; analytic remainder bounds control the continuum operator before applying the logarithm. The one-count identity is
\begin{equation}\label{eq:onecount}
 \Prob(N=1)=\Prob(N=0)\sum_j\frac{\lambda_j}{1-\lambda_j}.
\end{equation}
Its enclosure therefore needs resolvent control as well as a determinant enclosure. General projection and Nystr\"om convergence are established numerical tools; see Bornemann's Theorem~5.1 and Theorems~6.1--6.2, respectively~\cite{bornemann}. The retained finite result is a particular gap-aware rational-moment certificate with padded high-precision scalar logarithms, not a new general determinant algorithm.

The numerical certificate was inspected as saved evidence for this draft; it was not rerun. Its source and saved output are included unchanged. The supplied v0.5 fragment \texttt{U21V/PolygonCertificate.lean} verifies arithmetic implications of stated bounds. It does not check the matrix construction, the analytic Taylor remainder, the continuum determinant, or the scalar-logarithm implementation. Its arithmetic statement and the source certificate are mapped separately in the proof map.

The matched-shape figure is reproducible evaluation of \eqref{eq:chordpressure}--\eqref{eq:rectrate} using \eqref{eq:Lsine}. Its code, CSV data and numerical agreement with the saved $q=0.05$ values are supplied. Those diagnostics illustrate an ordering proved analytically; they are not rigorous interval arithmetic and add no new theorem.


\begin{thebibliography}{99}
\small
\bibitem{gouraud}
G.~Gouraud, P.~Le Doussal and G.~Schehr,
``Hole probability for noninteracting fermions in a $d$-dimensional trap,''
\emph{EPL} \textbf{137}, 50003 (2022).
\href{https://doi.org/10.1209/0295-5075/ac4aca}{doi:10.1209/0295-5075/ac4aca};
\href{https://arxiv.org/abs/2104.08574v1}{arXiv:2104.08574v1}.

\bibitem{bdikI}
T.~Bothner, P.~Deift, A.~Its and I.~Krasovsky,
``On the asymptotic behavior of a log gas in the bulk scaling limit in the presence of a varying external potential I,''
\href{https://arxiv.org/abs/1407.2910v2}{arXiv:1407.2910v2};
\href{https://doi.org/10.1007/s00220-015-2357-1}{doi:10.1007/s00220-015-2357-1}.

\bibitem{bdikII}
T.~Bothner, P.~Deift, A.~Its and I.~Krasovsky,
``On the asymptotic behavior of a log gas in the bulk scaling limit in the presence of a varying external potential II,''
\href{https://arxiv.org/abs/1512.02883v1}{arXiv:1512.02883}.

\bibitem{bdikReview}
T.~Bothner, P.~Deift, A.~Its and I.~Krasovsky,
``The sine process under the influence of a varying potential,''
\emph{J. Math. Phys.} \textbf{59}, 091414 (2018).
\href{https://doi.org/10.1063/1.5050394}{doi:10.1063/1.5050394};
\href{https://arxiv.org/abs/1807.11387v1}{arXiv:1807.11387v1}.

\bibitem{holcomb}
D.~Holcomb and B.~Valk\'o,
``Large deviations for the Sine$_\beta$ and Sch$_\tau$ processes,''
\href{https://arxiv.org/abs/1311.2981v2}{arXiv:1311.2981v2}.

\bibitem{bbl}
T.~Bayraktar, T.~Bloom and N.~Levenberg,
``Pluripotential theory and convex bodies,''
\href{https://arxiv.org/abs/1612.04677v1}{arXiv:1612.04677v1}.

\bibitem{witt}
D.~Witt Nystr\"om,
``Transforming metrics on a line bundle to the Okounkov body,''
\emph{Ann. Sci. \'Ec. Norm. Sup\'er.} \textbf{47}, 1111--1161 (2014).
\href{https://arxiv.org/abs/0903.5167v2}{arXiv:0903.5167v2}.

\bibitem{gardner}
R.~J.~Gardner,
``The Brunn--Minkowski inequality,''
\emph{Bull. Amer. Math. Soc.} \textbf{39}, 355--405 (2002).
\href{https://doi.org/10.1090/S0273-0979-02-00941-2}{doi:10.1090/S0273-0979-02-00941-2}.

\bibitem{soshnikov}
A.~Soshnikov,
``Determinantal random point fields,''
\emph{Russian Math. Surveys} \textbf{55}, 923--975 (2000).
\href{https://arxiv.org/abs/math/0002099v4}{arXiv:math/0002099v4}.

\bibitem{hkpv}
J.~B.~Hough, M.~Krishnapur, Y.~Peres and B.~Vir\'ag,
``Determinantal processes and independence,''
\emph{Probability Surveys} \textbf{3}, 206--229 (2006).
\href{https://doi.org/10.1214/154957806000000078}{doi:10.1214/154957806000000078};
\href{https://arxiv.org/abs/math/0503110v2}{arXiv:math/0503110v2}.

\bibitem{egidi}
M.~Egidi and I.~Veseli\'c,
``Scale-free unique continuation estimates and Logvinenko--Sereda theorems on the torus,''
\emph{Ann. Henri Poincar\'e} \textbf{21}, 3757--3790 (2020).
\href{https://doi.org/10.1007/s00023-020-00957-7}{doi:10.1007/s00023-020-00957-7};
\href{https://arxiv.org/abs/1609.07020v6}{arXiv:1609.07020v6}.

\bibitem{kovrijkine}
O.~Kovrijkine (arXiv name: O.~Kovrizhkin),
``Some results related to the Logvinenko--Sereda theorem,''
\emph{Proc. Amer. Math. Soc.} \textbf{129}, 3037--3047 (2001).
\href{https://arxiv.org/abs/math/0012186}{arXiv:math/0012186}.

\bibitem{totik}
V.~Totik,
``Bernstein-type inequalities,''
\emph{J. Approx. Theory} \textbf{164}, 1390--1401 (2012).
\href{https://www.math.u-szeged.hu/pot/6Videnskii.pdf}{Author's full text}.

\bibitem{yuan}
X.~Yuan,
``On volumes of arithmetic line bundles,''
\href{https://arxiv.org/abs/0811.0226v2}{arXiv:0811.0226v2}.

\bibitem{murciano}
S.~Murciano, P.~Ruggiero and P.~Calabrese,
``Symmetry resolved entanglement in two-dimensional systems via dimensional reduction,''
\emph{J. Stat. Mech.} (2020), 083102.
\href{https://doi.org/10.1088/1742-5468/aba1e5}{doi:10.1088/1742-5468/aba1e5};
\href{https://arxiv.org/abs/2003.11453v3}{arXiv:2003.11453v3}.

\bibitem{darroch}
J.~N.~Darroch,
``On the distribution of the number of successes in independent trials,''
\emph{Ann. Math. Statist.} \textbf{35}, 1317--1321 (1964).
\href{https://doi.org/10.1214/aoms/1177703287}{doi:10.1214/aoms/1177703287}.

\bibitem{berwald}
D.~Langharst and E.~Putterman,
``Weighted Berwald's inequality,''
\href{https://arxiv.org/abs/2210.04438v7}{arXiv:2210.04438v7}.

\bibitem{thermal}
G.~Del Vecchio Del Vecchio, P.~Le Doussal and G.~Schehr,
``A transition in the hole probability at finite temperature for free fermions in $d$ dimensions,''
\href{https://arxiv.org/abs/2605.05431v1}{arXiv:2605.05431v1}.

\bibitem{kulikov}
A.~Kulikov and M.~Dam Larsen,
``Sharp estimates for eigenvalues of localization operators with applications to area laws,''
\href{https://arxiv.org/abs/2603.23832v1}{arXiv:2603.23832v1}.

\bibitem{bonami}
A.~Bonami and A.~Karoui,
``Spectral decay of time and frequency limiting operator,''
\href{https://arxiv.org/abs/1509.02646v1}{arXiv:1509.02646v1};
\href{https://doi.org/10.1016/j.acha.2015.05.003}{doi:10.1016/j.acha.2015.05.003}.

\bibitem{laptev}
A.~Laptev and Yu.~Safarov,
``Szeg\H{o} type limit theorems,''
\emph{J. Funct. Anal.} \textbf{138}, 544--559 (1996).
\href{https://www.ma.imperial.ac.uk/~alaptev/Papers/sz.pdf}{Authors' full text}.

\bibitem{karnik}
S.~Karnik, J.~Romberg and M.~A.~Davenport,
``Improved bounds for the eigenvalues of prolate spheroidal wave functions and discrete prolate spheroidal sequences,''
\href{https://arxiv.org/abs/2006.00427v2}{arXiv:2006.00427}.

\bibitem{bornemann}
F.~Bornemann,
``On the numerical evaluation of Fredholm determinants,''
\emph{Math. Comp.} \textbf{79}, 871--915 (2010).
\href{https://doi.org/10.1090/S0025-5718-09-02280-7}{doi:10.1090/S0025-5718-09-02280-7};
\href{https://arxiv.org/abs/0804.2543v2}{arXiv:0804.2543v2}.

\bibitem{marceca}
F.~Marceca, J.~L.~Romero and M.~Speckbacher,
``Eigenvalue estimates for Fourier concentration operators on two domains,''
\emph{Arch. Ration. Mech. Anal.} \textbf{248}, 35 (2024).
\href{https://doi.org/10.1007/s00205-024-01979-9}{doi:10.1007/s00205-024-01979-9};
\href{https://arxiv.org/abs/2301.11685v3}{arXiv:2301.11685v3}.

\bibitem{azimifard}
A.~Azimifard,
``Plunge bounds for Fourier concentration operators: geometry, smoothing, and wave packets,''
\href{https://arxiv.org/abs/2610.09406v1}{arXiv:2610.09406v1}, Lemma~8.1 and Proposition~12.1.
The author withdrew the preprint in v2 (24 November 2026), stating that its results would be incorporated into forthcoming joint work.
\end{thebibliography}
\end{document}